\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Order statistics that draw apart are less dependent in the reversed hazard rate order}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\SI}{\mathrm{SI}}
\newcommand{\RHR}{\mathrm{RHR}}
\newcommand{\HR}{\mathrm{HR}}
\newcommand{\Lbar}{\overline{\Lambda}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Order statistics that draw apart]{Order statistics that draw apart are less dependent\\in the reversed hazard rate order}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{62G30, 60E15, 62H20}
\keywords{order statistics, dependence order, reversed hazard rate, copula, dispersive order, convex transform order}

\begin{document}

\begin{abstract}
Let $X_{1:n}\le\dots\le X_{n:n}$ be the order statistics of a random sample from a continuous distribution. Av\'erous,
Genest and Kochar proved in 2005 that for $i<j$ the dependence of $X_{j:n}$ on $X_{i:n}$ decreases when $i$ and $j$ draw
apart, in the sense of an order that compares stochastic monotonicity. Kochar and Xu introduced in 2008 a stronger order,
which is based on reversed hazard rates. They proved the corresponding statement if the ranks of the more dependent pair are
neighbors or both pairs contain the maximum, and conjectured it in general. We prove the conjecture. The problem is reduced to
the effect of one additional exponential variable on the distribution of an exponential order statistic. We let the scale of this
variable grow from $0$, and the inequality that is needed at every moment follows from a chain of Riccati equations. The same
argument gives a companion for the dependence of $X_{i:n}$ on $X_{j:n}$, with hazard rates in place of reversed hazard rates. An
example with $n=3$ shows that the two kinds of rates cannot be exchanged. We also show that a statement about the convex
transform order, which was suggested as a way to prove the conjecture, is false in general.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{How much does one order statistic tell about another one?}

Let $X_{1:n}\le X_{2:n}\le\dots\le X_{n:n}$ be the order statistics of a random sample from a continuous distribution. If $n$
machines are started at the same moment, then $X_{i:n}$ is the time of the $i$th breakdown. If the first breakdown comes late, we
expect that the second one comes late as well. About the last breakdown the first one tells us less. In this sense two order
statistics should become less dependent when their ranks draw apart.

To make this precise, let $(X,Y)$ be a pair of random variables. Let $H_{[s]}$ be the distribution function of the conditional law of
$Y$ given $X=s$, and let $\xi_p$ be the $p$-quantile of $X$. We assume that these conditional laws have no atoms. For $0<p\le q<1$ let
\begin{equation}\label{eq:Lambda}
  \Lambda_{p,q}=H_{[\xi_q]}\circ H_{[\xi_p]}^{-1}\quad\text{on }(0,1),\qquad\Lambda_{p,q}(1)=1 .
\end{equation}
If $X$ is raised from its $p$-quantile to its $q$-quantile, then an event $\{Y\le t\}$ that had the conditional probability $u$ gets the
conditional probability $\Lambda_{p,q}(u)$. If $X$ and $Y$ are independent, then $\Lambda_{p,q}(u)=u$. If $Y$ tends to grow with $X$,
then $\Lambda_{p,q}(u)\le u$, and the smaller $\Lambda_{p,q}(u)$ is, the more $Y$ depends on $X$. Strictly increasing transformations
of $X$ and of $Y$ do not change $\Lambda_{p,q}$. So this function depends only on the copula of the pair, and it can be used to compare
pairs with different marginal laws.

For example, let $X$ be the smallest of three values, and let $Y$ be the middle one or the largest one. If the smallest value is
raised from its $\frac19$-quantile to its $\frac89$-quantile, then for every continuous parent distribution
\begin{equation}\label{eq:example}
  \Lambda(u)=\max(0,\,4u-3)\ \text{ for }Y=X_{2:3},\qquad
  \Lambda(u)=\max(0,\,2\sqrt u-1)^2\ \text{ for }Y=X_{3:3},
\end{equation}
as we show in Section~\ref{sec:reduction}. A time before which the last breakdown comes with probability $0.81$ if the first one is
early has only the probability $0.64$ if the first one is late. For the second breakdown the probability falls from $0.81$ to $0.24$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=3.2]
\draw[->] (0,0) -- (1.1,0) node[right] {$u$};
\draw[->] (0,0) -- (0,1.1) node[above] {$\Lambda(u)$};
\draw (1,0.02) -- (1,-0.02) node[below] {$1$};
\draw (0.02,1) -- (-0.02,1) node[left] {$1$};
\draw[dashed] (0,0) -- (1,1);
\draw[thick] plot[domain=0.5:1,samples=50] ({\x*\x},{(2*\x-1)*(2*\x-1)});
\draw[very thick] (0.75,0) -- (1,1);
\node[rotate=45] at (0.3,0.37) {\small independent};
\node[rotate=50] at (0.62,0.47) {\small $Y=X_{3:3}$};
\node at (1.05,0.35) {\small $Y=X_{2:3}$};
\end{tikzpicture}
\qquad
\begin{tabular}[b]{cccc}
\toprule
$u$ & $Y=X_{2:3}$ & $Y=X_{3:3}$ & quotient\\
\midrule
$0.64$ & $0$ & $0.36$ & $0$\\
$0.81$ & $0.24$ & $0.64$ & $0.375$\\
$0.9025$ & $0.61$ & $0.81$ & $0.753$\\
$0.9604$ & $0.8416$ & $0.9216$ & $0.913$\\
$1$ & $1$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\caption{The functions \eqref{eq:example}: the smallest of three values is raised from its $\frac19$-quantile to its
$\frac89$-quantile. The graph for $X_{2:3}$ is lower, and the quotient of the two functions increases.}\label{fig:example}
\end{figure}

\begin{definition}\label{def:orders}
Let $\Lambda^1_{p,q}$ and $\Lambda^2_{p,q}$ be the functions \eqref{eq:Lambda} of two pairs $(X_1,Y_1)$ and $(X_2,Y_2)$.
\begin{enumerate}
\item[(a)] $(Y_1|X_1)\prec_{\SI}(Y_2|X_2)$ if $\Lambda^2_{p,q}(u)\le\Lambda^1_{p,q}(u)$ for all $0<p\le q<1$ and $0<u\le1$.
\item[(b)] $(Y_1|X_1)\prec_{\RHR}(Y_2|X_2)$ if for all $0<p\le q<1$ and $0<u\le v\le1$
\begin{equation}\label{eq:RHR}
  \Lambda^2_{p,q}(u)\,\Lambda^1_{p,q}(v)\le\Lambda^2_{p,q}(v)\,\Lambda^1_{p,q}(u).
\end{equation}
\end{enumerate}
\end{definition}

In both cases one says that $Y_1$ depends less on $X_1$ than $Y_2$ depends on $X_2$. The order (a), \emph{more stochastically
increasing}, was defined in this form by Av\'erous, Genest and Kochar \cite{AGK}. The order (b), \emph{more RHR} for
\emph{reversed hazard rate}, was introduced by Kochar and Xu \cite[Definition 1]{KX}, who attribute the idea to Cap\'era\`a and
Genest \cite{CG}. (They include $q=1$, but the law of the pair does not determine the conditional law there. We take $q<1$ as in
\cite{AGK}.) With $v=1$ one sees that (b) implies (a). Where $\Lambda^1_{p,q}>0$, condition \eqref{eq:RHR}
says that the quotient $\Lambda^2_{p,q}/\Lambda^1_{p,q}$ is nondecreasing.

There is another way to read (b). Fix $p\le q$ and a level $v$, and let $t_i$ be the $v$-quantile of $Y_i$ given that $X_i$ is at
its $p$-quantile. If we also know that $Y_i\le t_i$, then $\Lambda^i_{p,q}(w)$ is replaced by the quotient
$\Lambda^i_{p,q}(vw)/\Lambda^i_{p,q}(v)$, if this is defined. So (b) says that the inequality in (a) remains true if in both pairs $Y_i$ is known to lie
below a quantile of the same level. We have such information about the machines, for instance, if an inspection shows that the later one
of the two breakdowns has already happened.

\subsection{What was known}

Let $X_{1:n}\le\dots\le X_{n:n}$ and $X'_{1:n'}\le\dots\le X'_{n':n'}$ be the order statistics of two random samples, and let
$1\le i<j\le n$ and $1\le i'<j'\le n'$. Consider the conditions
\begin{equation}\label{eq:cond}
  i'\le i,\qquad n-i\le n'-i',\qquad n'-j'\le n-j.
\end{equation}
The last two of them give $j-i\le j'-i'$. For $n=n'$ they say that $i'\le i<j\le j'$, so the ranks $i'$ and $j'$ are further
apart than $i$ and $j$. Av\'erous, Genest and Kochar proved that \eqref{eq:cond} implies
$(X'_{j':n'}|X'_{i':n'})\prec_{\SI}(X_{j:n}|X_{i:n})$ \cite[Proposition 2]{AGK}. (They list $j-i\le j'-i'$ as a fourth
condition.) It follows that Kendall's tau, Spearman's rho and all other measures of concordance are at most as large for the
first pair as for the second one \cite[Corollary 8]{AGK}. Before that, Tukey \cite{Tukey} and Kim and David \cite{KD} had
compared covariances. At the end of \cite{AGK} the authors propose to look for conditions under which $\prec_{\SI}$ can be
replaced by a stronger order.

Kochar and Xu \cite[Theorem 1]{KX} proved that \eqref{eq:cond} implies
$(X'_{j':n'}|X'_{i':n'})\prec_{\RHR}(X_{j:n}|X_{i:n})$ in two cases: if $j-i=1$, and if $j=n$ and $j'=n'$. They conjectured
that the main result of \cite{AGK} ``can be generalized to the more RHR ordering'' \cite[p.~2178]{KX}, which means the following.

\begin{conjecture}[Kochar and Xu {\cite[Section 5]{KX}}]\label{conj:KX}
The conditions \eqref{eq:cond} imply $(X'_{j':n'}|X'_{i':n'})\prec_{\RHR}(X_{j:n}|X_{i:n})$ for all order statistics of
random samples from continuous distributions.
\end{conjecture}

The smallest open case was $n=n'=4$, $i=i'=1$, $j=3$, $j'=4$. Kochar and Xu also noted that the conjecture would follow from a
statement about the convex transform order for exponential samples. We show in Section~\ref{sec:convex} that this statement is false
in general, and that it already fails where it would be needed for the case just mentioned. We know of no later progress. The thesis of
Xu \cite{Xu}, which refers to \cite{KX} in Chapter 4, the review \cite{KXreview} and Chapter 8 of the book \cite{Ko} contain no further case.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $X_{i:n},X_{j:n}$ and $X'_{i':n'},X'_{j':n'}$ be order statistics of random samples from continuous distributions, with
$1\le i<j\le n$ and $1\le i'<j'\le n'$. If \eqref{eq:cond} holds, then $(X'_{j':n'}|X'_{i':n'})\prec_{\RHR}(X_{j:n}|X_{i:n})$. So
Conjecture~\ref{conj:KX} is true.
\end{theorem}

Kochar and Xu \cite[p.~2175]{KX} also define an order with hazard rates. Let $\overline H_{[s]}=1-H_{[s]}$ and
$\Lbar_{p,q}=\overline H_{[\xi_q]}\circ\overline H_{[\xi_p]}^{-1}$, so that $\Lbar_{p,q}(u)=1-\Lambda_{p,q}(1-u)$ for $0<u<1$, and
$\Lbar_{p,q}(1)=1$. Then $(Y_1|X_1)\prec_{\HR}(Y_2|X_2)$ means that for all $0<p\le q<1$ and $0<v\le u\le1$
\begin{equation}\label{eq:HR}
  \Lbar^2_{p,q}(u)\,\Lbar^1_{p,q}(v)\le\Lbar^2_{p,q}(v)\,\Lbar^1_{p,q}(u).
\end{equation}
So now the quotient $\Lbar^2_{p,q}/\Lbar^1_{p,q}$ is nonincreasing. This order also implies $\prec_{\SI}$. It is the right one if we
ask how the lower one of two order statistics depends on the upper one.

\begin{theorem}\label{thm:lower}
In the situation of Theorem~\ref{thm:main} suppose that $i'\le i$, $j\le j'$ and $n'-j'\le n-j$ instead of \eqref{eq:cond}. Then
$(X'_{i':n'}|X'_{j':n'})\prec_{\HR}(X_{i:n}|X_{j:n})$.
\end{theorem}

For $n=n'$ the assumption is again $i'\le i<j\le j'$. With $\prec_{\SI}$ in place of $\prec_{\HR}$ the statement follows from
\cite{AGK}, because $\prec_{\SI}$ does not change if we change the signs of all variables. We show in Section~\ref{sec:exchange}
that neither theorem remains true if $\prec_{\RHR}$ and $\prec_{\HR}$ are exchanged, already for $n=n'=3$.

For the proof we take exponential samples, as in \cite{AGK} and \cite{KX}. Then $X_{j:n}-X_{i:n}$ is independent of $X_{i:n}$ and is
distributed like a sum of independent exponential variables. Under \eqref{eq:cond} the sum for $X'_{j':n'}-X'_{i':n'}$ is obtained from
this one by adding further variables, one at a time. We let the scale of an additional variable grow from $0$ to its final value and
differentiate. What is needed at every moment is that a certain function of one variable is monotone (Lemma~\ref{lem:W}). This
follows from an inequality between the derivatives of three functions, each of which drives the next one by a Riccati equation
(Lemma~\ref{lem:P}).

\section{One additional exponential variable}\label{sec:reduction}

Let $E,E',E_1,E_2,\dots$ be independent standard exponential variables. For $1\le r\le N$ let $F_{r:N}$ be the distribution
function of the $r$th order statistic of a sample of $N$ standard exponential variables. This order statistic is distributed
like
\begin{equation}\label{eq:sum}
  \sum_{k=N-r+1}^N\frac{E_k}k
\end{equation}
(see \cite{Renyi}), and its density on $(0,\infty)$ is proportional to $(1-e^{-x})^{r-1}e^{-(N-r+1)x}$. For a distribution function
$F$ that is $0$ on $(-\infty,0]$ and has a positive continuous density on $(0,\infty)$, and for $c\in\RR$, let
\[
  \Phi_F^c(u)=F\bigl(F^{-1}(u)-c\bigr)\qquad(0<u<1).
\]

Order statistics from an arbitrary continuous distribution are strictly increasing functions of the order statistics of an
exponential sample. So for a pair of order statistics the function \eqref{eq:Lambda} does not depend on the parent law
\cite[Lemma 6]{AGK}, and we can take the standard exponential law. It has no memory. Hence, given $X_{i:n}=s$, the difference
$X_{j:n}-s$ has the distribution function $F=F_{j-i:n-i}$. This gives $H_{[s]}(t)=F(t-s)$ and \cite[(9)]{AGK}
\begin{equation}\label{eq:LambdaPhi}
  \Lambda_{p,q}=\Phi_F^c,\qquad F=F_{j-i:n-i},\qquad c=\xi_q-\xi_p\ge0,
\end{equation}
where $\xi_p$ and $\xi_q$ are quantiles of $F_{i:n}$. In the example above, $F_{1:3}(x)=1-e^{-3x}$ and
$c=\frac13\log\frac{1-1/9}{1-8/9}=\log2$. With $F_{1:2}(x)=1-e^{-2x}$ and $F_{2:2}(x)=(1-e^{-x})^2$ we get \eqref{eq:example}.

The following proposition is the main step. We prove it in Sections~\ref{sec:riccati} and~\ref{sec:flow}.

\begin{proposition}\label{prop:one}
Let $r\ge1$, $a>0$ and $\mu>0$ be real numbers with $\mu\ge a-1$. Let $X$ have a density on $(0,\infty)$ that is proportional to
$(1-e^{-x})^{r-1}e^{-ax}$, let $E$ be a standard exponential variable that is independent of $X$, and let $F$ and $G$ be the
distribution functions of $X$ and $X+E/\mu$. Then for $0<u\le v<1$
\begin{align}
  \Phi_F^c(u)\,\Phi_G^c(v)&\le\Phi_F^c(v)\,\Phi_G^c(u)\qquad\text{if }c>0,\label{eq:plus}\\
  \Phi_F^c(u)\,\Phi_G^c(v)&\ge\Phi_F^c(v)\,\Phi_G^c(u)\qquad\text{if }c<0.\label{eq:minus}
\end{align}
\end{proposition}

\begin{corollary}\label{cor:steps}
Let $1\le r\le N$ and $1\le r'\le N'$ with $N\le N'$ and $N'-r'\le N-r$, and let $F=F_{r:N}$ and $G=F_{r':N'}$. Then for
$c\ge c'\ge0$ and $0<u\le v<1$
\[
  \Phi_F^c(u)\,\Phi_G^{c'}(v)\le\Phi_F^c(v)\,\Phi_G^{c'}(u)\qquad\text{and}\qquad
  \Phi_F^{-c}(u)\,\Phi_G^{-c'}(v)\ge\Phi_F^{-c}(v)\,\Phi_G^{-c'}(u).
\]
\end{corollary}

\begin{proof}
First let $c=c'>0$. We go from $(r,N)$ to $(r',N')$ by $N'-N$ steps $(r,N)\to(r+1,N+1)$, which do not change $N-r$, followed by
$(N-r)-(N'-r')$ steps $(r,N)\to(r+1,N)$, in which $r<N$ because $r'\le N'$. By \eqref{eq:sum} a step of the first kind adds an
independent variable $E/(N+1)$ to the order statistic, and a step of the second kind adds $E/(N-r)$. In
Proposition~\ref{prop:one} we have $a=N-r+1$, so both rates $\mu$ are at least $a-1$, and the inequalities hold for every single
step. They also hold for a composition of steps from $F$ to $G$ and from $G$ to $K$: we multiply the inequality for $F,G$ by the
one for $G,K$ and divide by $\Phi_G^c(u)\Phi_G^c(v)$. In \eqref{eq:minus} all values are positive. In \eqref{eq:plus} there is nothing to
show if $\Phi_F^c(u)=0$. Otherwise $G^{-1}(u)\ge F^{-1}(u)>c$, since every step adds a positive variable, and so $\Phi_G^c(u)$ and
$\Phi_G^c(v)$ are positive.

Now let $c>c'\ge0$. The density of $F$ is log-concave because $r\ge1$, and hence $F$ is log-concave on $(0,\infty)$, see
\eqref{eq:logconcave} below. Therefore $x\mapsto F(x-c)/F(x-c')$ is nondecreasing on $(c',\infty)$, and
$x\mapsto F(x+c)/F(x+c')$ is nonincreasing on $(0,\infty)$. In other words,
\[
  \Phi_F^c(u)\,\Phi_F^{c'}(v)\le\Phi_F^c(v)\,\Phi_F^{c'}(u),\qquad
  \Phi_F^{-c}(u)\,\Phi_F^{-c'}(v)\ge\Phi_F^{-c}(v)\,\Phi_F^{-c'}(u).
\]
We multiply these inequalities by the ones for $c'$, which we already have (they are trivial if $c'=0$), and divide by
$\Phi_F^{c'}(u)\Phi_F^{c'}(v)$ or $\Phi_F^{-c'}(u)\Phi_F^{-c'}(v)$. If $\Phi_F^{c'}(u)=0$, then $\Phi_F^c(u)=0$, and there is
nothing to show.
\end{proof}

We also need a known fact, which says that $X'_{i':n'}$ is less dispersed than $X_{i:n}$. For exponential samples and the
quantiles $\xi$ of $X_{i:n}$ and $\xi'$ of $X'_{i':n'}$ we have \cite[Lemma 2.1]{KKdisp}, \cite[(8)]{AGK}
\begin{equation}\label{eq:disp}
  \xi'_q-\xi'_p\le\xi_q-\xi_p\quad(0<p\le q<1)\qquad\text{if }i'\le i\text{ and }n-i\le n'-i'.
\end{equation}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:lower} from Proposition~\ref{prop:one}]
For Theorem~\ref{thm:main} we use \eqref{eq:LambdaPhi} for both pairs. Let $r=j-i$, $N=n-i$, $r'=j'-i'$ and $N'=n'-i'$. By
\eqref{eq:cond} we have $N\le N'$ and $N'-r'=n'-j'\le n-j=N-r$, and by \eqref{eq:disp} the numbers $c=\xi_q-\xi_p$ and
$c'=\xi'_q-\xi'_p$ satisfy $c\ge c'\ge0$. So the first inequality of Corollary~\ref{cor:steps} is \eqref{eq:RHR} for $u\le v<1$. For
$v=1$ we let $v$ tend to $1$.

For Theorem~\ref{thm:lower} we take the law of $-E$ as the parent law. Then $X_{j:n}=-Z_{n+1-j:n}$, where
$Z_{1:n}\le\dots\le Z_{n:n}$ are the order statistics of a standard exponential sample. If $X_{j:n}=-s$, that is $Z_{n+1-j:n}=s$, then
\[
  \overline H_{[-s]}(-t)=P(Z_{n+1-i:n}<t\mid Z_{n+1-j:n}=s)=F(t-s),\qquad F=F_{j-i:j-1}.
\]
The $p$-quantile of $X_{j:n}$ is $-\eta_{1-p}$, where $\eta$ stands for the quantiles of $Z_{n+1-j:n}$. So
$\Lbar_{p,q}=\Phi_F^{-c}$ with $c=\eta_{1-p}-\eta_{1-q}\ge0$. Let $r=j-i$, $N=j-1$, $r'=j'-i'$ and $N'=j'-1$. Then $N\le N'$ and
$N'-r'=i'-1\le i-1=N-r$. The inequality $c\ge c'$ follows from \eqref{eq:disp}, applied to the ranks $n+1-j$ and $n'+1-j'$,
since $n'+1-j'\le n+1-j$ and $j-1\le j'-1$. So the second inequality of Corollary~\ref{cor:steps} is \eqref{eq:HR}, with the
names $u$ and $v$ exchanged. For $u=1$ in \eqref{eq:HR} we take a limit again.
\end{proof}

\section{A chain of Riccati equations}\label{sec:riccati}

In this section $r\ge1$, $a>0$ and $\kappa>0$ are real numbers with $\kappa\ge a-1$, and $f(x)=C(1-e^{-x})^{r-1}e^{-ax}$ is the
density of $X$ on $(0,\infty)$. Let $g$ be the density of $X+E/\kappa$, let $G$ be its distribution function, and let $h$ be the
density of $X+(E+E')/\kappa$. All functions are considered on $(0,\infty)$, where $f,g,h$ are positive and smooth. We have
$g(y)=\kappa\int_0^yf(x)e^{-\kappa(y-x)}\,dx$, and $h$ arises from $g$ in the same way. So $g'=\kappa(f-g)$ and $h'=\kappa(g-h)$. Let
\[
  Q_0=\kappa+\frac{f'}f,\qquad Q_1=\kappa\,\frac fg,\qquad Q_2=\kappa\,\frac gh,\qquad m=\frac hg=\frac\kappa{Q_2}.
\]
Then $g'/g=Q_1-\kappa$ and $h'/h=Q_2-\kappa$. By logarithmic differentiation we get
\begin{equation}\label{eq:riccati}
  Q_1'=Q_1(Q_0-Q_1),\qquad Q_2'=Q_2(Q_1-Q_2),\qquad m'=\kappa-Q_1m .
\end{equation}
Let $w(y)=1/(e^y-1)$. Then $w'=-w(1+w)$ and $Q_0=(r-1)w+\kappa-a$. We put $P_k=-Q_k'$ for $k=0,1,2$, so
\[
  P_0=(r-1)\,w(1+w),\qquad P_1=Q_1(Q_1-Q_0),\qquad P_2=Q_2(Q_2-Q_1).
\]

\begin{lemma}\label{lem:P}
We have $0\le P_0<P_1<P_2$ on $(0,\infty)$. In particular, $Q_1$, $Q_2$ and $Q_2-Q_1$ are strictly decreasing.
\end{lemma}

\begin{proof}
Let $D_1=Q_1-Q_0$ and $D_2=Q_2-Q_1$. Then $D_1'=P_0-P_1$ and $D_2'=P_1-P_2$. Moreover,
$P_0'=(r-1)\,w'(1+2w)=-(1+2w)P_0$. For $y\to0$ we have $f=Cy^{r-1}(1+O(y))$, so $g=\frac{\kappa C}r\,y^r(1+O(y))$ and
$h=\frac{\kappa^2C}{r(r+1)}\,y^{r+1}(1+O(y))$. This gives
\[
  Q_k=\frac{r-1+k}y+O(1),\qquad P_k=\frac{r-1+k}{y^2}+O\Bigl(\frac1y\Bigr)\qquad(k=0,1,2).
\]
Hence $P_0<P_1<P_2$ near $0$.

\emph{Proof of $P_0<P_1$.} If $r=1$, then $P_0=0$ and $D_1'=-Q_1D_1$. So $D_1$ has no zero. It is positive near $0$, hence
everywhere, and $P_1=Q_1D_1>0$. Now let $r>1$, so that $P_0>0$. Suppose that $P_1-P_0$ has a zero, and let $y_0$ be the
smallest one. At $y_0$ we have
\[
  (P_1-P_0)'=Q_1'D_1+Q_1D_1'-P_0'=-P_1D_1+Q_1(P_0-P_1)+(1+2w)P_0=P_0\,(1+2w-D_1).
\]
Since $Q_1>0$ and $Q_1D_1=P_1=P_0>0$, we have $D_1>0$, and $D_1$ is a zero of the polynomial $\chi(t)=t^2+Q_0t-P_0$, because
$Q_1=Q_0+D_1$. As $\chi(0)<0$, this polynomial has exactly one positive zero, and it is positive to the right of it. But
\begin{align*}
  \chi(1+2w)&=(1+2w)\bigl(1+2w+(r-1)w+\kappa-a\bigr)-(r-1)\,w(1+w)\\
  &=(1+2w)(1+2w+\kappa-a)+(r-1)\,w^2>0,
\end{align*}
since $\kappa-a\ge-1$. Therefore $D_1<1+2w$, and the derivative of $P_1-P_0$ at $y_0$ is positive. This is impossible, because
$P_1-P_0$ is positive on $(0,y_0)$ and $0$ at $y_0$.

\emph{Proof of $P_1<P_2$.} Suppose that $P_2-P_1$ has a zero, and let $y_1$ be the smallest one. At $y_1$ we have
$Q_2D_2=P_2=P_1=Q_1D_1>P_0\ge0$. So $D_1$ and $D_2$ are positive, and $Q_1D_1=(Q_1+D_2)D_2>Q_1D_2$ shows that $D_1>D_2$. Hence at $y_1$
\[
  (P_2-P_1)'=-P_2D_2+Q_2(P_1-P_2)+P_1D_1-Q_1(P_0-P_1)=P_1(D_1-D_2)+Q_1(P_1-P_0)>0,
\]
and this is impossible for the same reason as before.
\end{proof}

\begin{lemma}\label{lem:sigma}
Let $\rho=g/G$ and $\sigma=\kappa+\rho$. Then $\sigma\ge Q_2$.
\end{lemma}

\begin{proof}
We use a standard fact. If a density $g$ on $(0,\infty)$ is log-concave, then its distribution function $G$ is log-concave,
since with $g=0$ on $(-\infty,0]$ the function
\begin{equation}\label{eq:logconcave}
  \frac{G(y)}{g(y)}=\int_0^\infty\frac{g(y-t)}{g(y)}\,dt
\end{equation}
is nondecreasing in $y>0$. Our density $g$ is log-concave, because $g'/g=Q_1-\kappa$ is decreasing by Lemma~\ref{lem:P}. We put
$G=0$ on $(-\infty,0]$ and integrate by parts:
\[
  \frac{h(y)}{G(y)}=\frac\kappa{G(y)}\int_0^\infty g(y-t)e^{-\kappa t}\,dt
  =\kappa-\kappa^2\int_0^\infty\frac{G(y-t)}{G(y)}\,e^{-\kappa t}\,dt .
\]
Since $G$ is log-concave, the quotient $G(y-t)/G(y)$ is nondecreasing in $y>0$ for every $t\ge0$. So $h/G$ is nonincreasing. This means
that $h'/h\le g/G$, that is, $Q_2-\kappa\le\rho$.
\end{proof}

\begin{lemma}\label{lem:W}
For a real number $c\ne0$ let
\[
  W_c(y)=\rho(y-c)\,\bigl(m(y)-m(y-c)\bigr)\qquad(y>\max(0,c)).
\]
Then $W_c$ is strictly decreasing if $c>0$, and strictly increasing if $c<0$.
\end{lemma}

\begin{proof}
Let $z=y-c$. We have $\rho'=\rho(g'/g-\rho)=\rho(Q_1-\sigma)$. With \eqref{eq:riccati} we get
\begin{align*}
  \frac{W_c'(y)}{\rho(z)}&=\bigl(Q_1(z)-\sigma(z)\bigr)\bigl(m(y)-m(z)\bigr)+Q_1(z)m(z)-Q_1(y)m(y)\\
  &=m(y)\Bigl[Q_1(z)-Q_1(y)-\sigma(z)\Bigl(1-\frac{m(z)}{m(y)}\Bigr)\Bigr],\qquad
  1-\frac{m(z)}{m(y)}=\frac{Q_2(z)-Q_2(y)}{Q_2(z)} .
\end{align*}
By Lemma~\ref{lem:sigma} we have $\sigma(z)/Q_2(z)\ge1$. Let $c>0$. Then $z<y$, and $Q_2(z)-Q_2(y)>0$ by Lemma~\ref{lem:P}. So the
expression in square brackets is at most
\[
  Q_1(z)-Q_1(y)-Q_2(z)+Q_2(y)=(Q_2-Q_1)(y)-(Q_2-Q_1)(z),
\]
and this is negative because $Q_2-Q_1$ is strictly decreasing. If $c<0$, then $z>y$ and $Q_2(z)-Q_2(y)<0$. Now the expression in
square brackets is at least as large as the right side, which is positive in this case.
\end{proof}

\section{The scale of the additional variable grows}\label{sec:flow}

\begin{proof}[Proof of Proposition~\ref{prop:one}]
For $\theta\ge0$ let $G_\theta$ be the distribution function of $X+\theta E$. So $G_0=F$ and $G_{1/\mu}=G$. For
$0<\theta\le1/\mu$ we use the notation of Section~\ref{sec:riccati} with $\kappa=1/\theta$, and we write $g_\theta$, $h_\theta$,
$m_\theta$ and $\rho_\theta$. The condition $\kappa\ge a-1$ is satisfied, because $\kappa\ge\mu$.

The density $f$ is bounded, since $r\ge1$, and we put $f=0$ on $(-\infty,0]$. The variable $E+E'$ has the density $te^{-t}$. So we can
differentiate under the integral sign and get for $\theta>0$ and $y>0$
\[
  \frac{\partial}{\partial\theta}\,G_\theta(y)=\frac{\partial}{\partial\theta}\int_0^\infty e^{-t}F(y-\theta t)\,dt
  =-\int_0^\infty te^{-t}f(y-\theta t)\,dt=-h_\theta(y).
\]
Both this and $\frac\partial{\partial y}G_\theta(y)=g_\theta(y)>0$ are continuous in $(\theta,y)$. Let $0<u<1$ and
$T_u(\theta)=G_\theta^{-1}(u)$. By the implicit function theorem $T_u$ is differentiable for $\theta>0$, and from
$G_\theta(T_u(\theta))=u$ we get
\[
  T_u'(\theta)=\frac{h_\theta(T_u(\theta))}{g_\theta(T_u(\theta))}=m_\theta\bigl(T_u(\theta)\bigr).
\]

Now let $c\ne0$, and suppose that $F^{-1}(u)>c$. Since $X+\theta E\ge X$, we have $T_u(\theta)\ge F^{-1}(u)>c$. With $y=T_u(\theta)$ and
$z=y-c>0$ we obtain
\begin{equation}\label{eq:flow}
  \frac d{d\theta}\log G_\theta\bigl(T_u(\theta)-c\bigr)=\frac{-h_\theta(z)+g_\theta(z)\,m_\theta(y)}{G_\theta(z)}
  =\rho_\theta(z)\bigl(m_\theta(y)-m_\theta(z)\bigr)=W_c(y),
\end{equation}
where $W_c$ is the function of Lemma~\ref{lem:W} for $\kappa=1/\theta$. Let $u<v<1$. Then $T_u(\theta)<T_v(\theta)$. By
Lemma~\ref{lem:W} the function
\[
  \theta\mapsto\log G_\theta\bigl(T_u(\theta)-c\bigr)-\log G_\theta\bigl(T_v(\theta)-c\bigr)
\]
is strictly increasing on $(0,1/\mu]$ if $c>0$, and strictly decreasing if $c<0$. It is continuous at $\theta=0$, because
$G_\theta$ tends to $F$ uniformly and so the quantiles converge as well. Its values at $\theta=0$ and at $\theta=1/\mu$ are
$\log(\Phi_F^c(u)/\Phi_F^c(v))$ and $\log(\Phi_G^c(u)/\Phi_G^c(v))$. This proves \eqref{eq:plus} and \eqref{eq:minus} if
$F^{-1}(u)>c$. If $F^{-1}(u)\le c$, then $c>0$ and $\Phi_F^c(u)=0$, and \eqref{eq:plus} is trivial.
\end{proof}

\section{The two kinds of rates cannot be exchanged}\label{sec:exchange}

Theorem~\ref{thm:main} is false with $\prec_{\HR}$ in place of $\prec_{\RHR}$. Take $n=n'=3$, $i=i'=1$, $j=2$, $j'=3$ and the
levels $p=\frac19$, $q=\frac89$. By \eqref{eq:example} we have for $0<u\le\frac14$, with $s=\sqrt{1-u}$,
\[
  \Lbar^2(u)=4u=4(1-s)(1+s),\qquad\Lbar^1(u)=1-(2s-1)^2=4s(1-s),\qquad\frac{\Lbar^2(u)}{\Lbar^1(u)}=1+\frac1{\sqrt{1-u}} .
\]
This quotient is strictly increasing on $(0,\frac14]$, but for $\prec_{\HR}$ it would have to be nonincreasing.

Theorem~\ref{thm:lower} is false with $\prec_{\RHR}$ in place of $\prec_{\HR}$. Take $n=n'=3$, $j=j'=3$, $i=2$, $i'=1$ and the same
levels. By the proof of Theorem~\ref{thm:lower} we have $\Lbar^2=\Phi_F^{-c}$ and $\Lbar^1=\Phi_G^{-c}$ with $F=F_{1:2}$,
$G=F_{2:2}$ and $c=\frac13\log\frac{8/9}{1/9}=\log2$. For $0<u<1$ and $s=\sqrt{1-u}$ this gives
\[
  \Lambda^2(u)=1-\Lbar^2(1-u)=\tfrac14u=\tfrac14(1-s)(1+s),\qquad
  \Lambda^1(u)=1-\tfrac14(1+s)^2=\tfrac14(1-s)(3+s).
\]
The quotient $\Lambda^2/\Lambda^1=(1+s)/(3+s)$ is strictly decreasing in $u$, but for $\prec_{\RHR}$ it would have to be
nondecreasing.

\section{The convex transform order}\label{sec:convex}

A variable $X$ with distribution function $F$ is smaller than a variable $Y$ with distribution function $G$ in the \emph{convex
transform order}, written $X\le_cY$, if $G^{-1}\circ F$ is convex on $(0,\infty)$. Let $X_{i:n}$ now stand for order
statistics of standard exponential samples. Kochar and Xu \cite[Lemma 1]{KX} showed that the first inequality of
Corollary~\ref{cor:steps} holds for $c=c'$ if $X_{r':N'}\le_cX_{r:N}$. They remarked that Conjecture~\ref{conj:KX} would follow if
$X_{j:m}\le_cX_{i:n}$ were true whenever $i\le j$ and $m-j\le n-i$ \cite[p.~2178]{KX}. For $i=1$, and for $i=n$ and $j=m$, it is true
\cite[Lemma 2]{KX}.

\begin{proposition}\label{prop:convex}
If $2\le i\le j\le m$ and $m-j<n-i$, then $X_{j:m}\le_cX_{i:n}$ is false.
\end{proposition}

\begin{proof}
Let $F$ and $G$ be the distribution functions of $X_{j:m}$ and $X_{i:n}$, let $b=m-j+1$ and $d=n-i+1$, so $b<d$, and let
$y(x)=G^{-1}(F(x))$. From the densities we get constants $B,D>0$ such that for $x\to\infty$ and $y\to\infty$
\[
  1-F(x)=Be^{-bx}\bigl(1+O(e^{-x})\bigr),\qquad 1-G(y)=De^{-dy}\Bigl(1-\frac{(i-1)d}{d+1}\,e^{-y}+O(e^{-2y})\Bigr).
\]
The two sides are equal for $y=y(x)$. Taking logarithms we find
\[
  y(x)=\ell(x)-\frac{i-1}{d+1}\,e^{-y(x)}+O\bigl(e^{-2y(x)}\bigr)+O(e^{-x}),\qquad\ell(x)=\frac bd\,x+\frac1d\log\frac DB .
\]
In particular $y-\ell$ is bounded, and since $b<d$, the term $e^{-x}$ is of smaller order than $e^{-y(x)}$. So $y(x)-\ell(x)$ tends
to $0$ for $x\to\infty$, and because of $i\ge2$ it is negative for all large $x$. If $y$ were convex, then $y-\ell$ would be
convex with limit $0$ at infinity. Such a function is nonincreasing and hence nonnegative.
\end{proof}

For Conjecture~\ref{conj:KX} the statement would be needed with $j'-i'$, $n'-i'$, $j-i$, $n-i$ in the place of $j,m,i,n$. By
Proposition~\ref{prop:convex} it fails as soon as $j-i\ge2$ and $n'-j'<n-j$. For samples of the same size this means that it
fails whenever $j-i\ge2$ and $j<j'$.

In the smallest case $n=n'=4$, $i=i'=1$, $j=3$, $j'=4$ we would need $X_{3:3}\le_cX_{2:3}$. Here is a direct check. With
$\alpha=e^{-x}$ and $\beta=e^{-y}$ the equation $P(X_{3:3}>x)=P(X_{2:3}>y)$ becomes
$3\alpha-3\alpha^2+\alpha^3=3\beta^2-2\beta^3$, and the right side increases with $\beta\in(0,1)$. We take the three points
$x=\log25,\,\log100,\,\log400$, which are equally spaced, so $\alpha=\frac1{25},\frac1{100},\frac1{400}$. The left side is
$0.115264$, $0.029701$ and $0.00748126\dots$, and the solutions satisfy $\beta_1>0.211$, $\beta_2<0.1032$ and $\beta_3>0.0508$.
Hence $\beta_1\beta_3>0.01071>0.01066>\beta_2^2$, that is, $\frac12(y_1+y_3)<y_2$. So $y$ is not a convex function of $x$.

\section{Consequences and open questions}\label{sec:open}

For order statistics of samples from continuous distributions Theorem~\ref{thm:main} contains the following statements.
\begin{enumerate}
\item[(a)] $(X_{k:n}|X_{i:n})\prec_{\RHR}(X_{j:n}|X_{i:n})$ and
$(X_{k:n}|X_{i:n})\prec_{\RHR}(X_{k:n}|X_{j:n})$ for $1\le i<j<k\le n$.
\item[(b)] $(X_{j+1:n+1}|X_{i:n+1})\prec_{\RHR}(X_{j:n}|X_{i:n})\prec_{\RHR}(X_{j+1:n+1}|X_{i+1:n+1})$ for $1\le i<j\le n$.
\end{enumerate}
In \cite[Corollary 1]{KX} there are the cases $j=i+1$ of the first statement in (a), $k=n$ of the second one, and $j=n$ of the
first statement in (b). The versions with $\prec_{\SI}$, and the inequalities for Kendall's tau, Spearman's rho and other measures of
concordance that follow from them, are known from \cite{AGK} and are not new. New are the statements that need the stronger order, for
instance the comparison of laws that are truncated from above, which we described after Definition~\ref{def:orders}.

The theorem also extends to \emph{generalized order statistics} $X(1)\le\dots\le X(n)$ in the sense of Kamps \cite{Kamps} with parameters
$k>0$ and $m_1=\dots=m_{n-1}=m>-1$, because $r$ and $a$ in Proposition~\ref{prop:one} need not be integers. For exponential samples
$(m+1)(X(j)-X(i))$ is independent of $X(i)$ and has a density proportional to $(1-e^{-x})^{r-1}e^{-ax}$ with $r=j-i$ and
$a=\lambda+n-j$, where $\lambda=k/(m+1)$, and the steps in the proof of Corollary~\ref{cor:steps} add variables with the rates
$\lambda+n-i$ and $a-1\ge\lambda$. Hence \eqref{eq:cond} implies $(X'(j')|X'(i'))\prec_{\RHR}(X(j)|X(i))$ for two such families with the
same $m$ and $k$. With $\prec_{\SI}$ this is a case of \cite[Theorem 2.1]{KKgos}. For $k$-records, where $m=-1$, it was proved in
\cite[Theorem 2]{KX}. Ordinary order statistics have $k=1$ and $m=0$.

Finally we vary the size of the sample. If $i'>i$, then $\prec_{\SI}$ fails: when $p$ and $q$ tend to $0$ with a fixed quotient
$q/p>1$, the differences $\xi_q-\xi_p$ and $\xi'_q-\xi'_p$ are of the orders $p^{1/i}$ and $p^{1/i'}$, and the second one becomes too
large. So the first condition in \eqref{eq:cond} is necessary even for $\prec_{\SI}$. The second one is not. It is violated in the
following statement.

\begin{proposition}\label{prop:size}
For $1\le i<j\le n$ we have $(X_{j:n}|X_{i:n})\prec_{\SI}(X_{j:n+1}|X_{i:n+1})$.
\end{proposition}

\begin{proof}
We take exponential samples and put $M=n-i$, $r=j-i$ and $\beta=(M+1)/(M+2)$. By \eqref{eq:sum} the variables $\beta X_{i:n}$ and
$X_{i:n+1}$ are distributed like the sums of $\frac\beta kE_k$ and of $\frac1{k+1}E_k$ over $M<k\le n$. We have
$\frac\beta k\le\frac1{k+1}$ for these $k$, and $\frac\beta k\ge\frac1{k+1}$ for $k\le M+1$. If the scales of the terms in a sum of
independent exponential variables decrease, then the sum becomes less dispersed \cite[Lemma 4]{AGK}. So the differences $c'$ and $c$
of the $q$- and the $p$-quantile of $X_{i:n}$ and of $X_{i:n+1}$ satisfy $\beta c'\le c$. In the same way, a variable with the
distribution function $F=F_{r:M+1}$ is less dispersed than $\beta$ times a variable with the distribution function $G=F_{r:M}$, because
now the sums run over $M-r<k\le M$. Hence $\Phi_F^c(u)\le G\bigl(G^{-1}(u)-c/\beta\bigr)\le\Phi_G^{c'}(u)$ for $0<u<1$, and the claim
follows from \eqref{eq:LambdaPhi}.
\end{proof}

So for fixed ranks the dependence grows with $n$. In particular, Kendall's tau of $X_{i:n}$ and $X_{j:n}$ does not decrease when $n$ grows.
Av\'erous, Genest and Kochar saw this in their tables, proved it in special cases and left it open in general \cite[p.~169]{AGK}. The
following questions remain.

\begin{enumerate}
\item[(1)] Do the orders $\prec_{\SI}$ and $\prec_{\RHR}$ agree for pairs of order statistics? If so, then Proposition~\ref{prop:size}
is true with $\prec_{\RHR}$. In numerical tests we found no pairs for which they differ.
\item[(2)] For which sums $X$ of independent exponential variables, and for which $\mu>0$, is Proposition~\ref{prop:one} true? Not for
all: if $X$ is the sum of $100$ standard exponential variables, $\mu=1/1000$ and $c=5$, then $\Phi_F^c/\Phi_G^c$ falls from $0.290$ at
$u=0.001$ to $0.267$ at $u=0.02$. An answer would help with generalized order statistics whose parameters $m_l$ are not all equal.
\item[(3)] For independent exponential variables with different rates Kochar \cite{Kochar} showed that $X_{j:n}$ depends less on
$X_{1:n}$ than in the case of equal rates, in the sense of $\prec_{\SI}$. Is this true for $\prec_{\RHR}$?
\end{enumerate}

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no packages and run for less than a minute each. The proofs
do not use them.

The program \file{verify.py} works from the definitions with a uniform parent law. It encloses every real quantity between two whole
multiples of $2^{-128}$, so an inequality that passes the test is proved for the levels in question. It confirms \eqref{eq:RHR} and
\eqref{eq:HR} for $n,n'\le7$ at $5$ levels for $p,q$ and $8$ levels for $u,v$. For \eqref{eq:RHR} these are $616$ pairs of triples
$(i,j,n)$, $(i',j',n')$ with \eqref{eq:cond}, of which $169$ are not covered by \cite[Theorem 1]{KX}. The program finds failures if one of
the conditions \eqref{eq:cond} is dropped, and it checks the numbers in Figure~\ref{fig:example} and at the end of
Section~\ref{sec:convex}.

The program \file{second\_check.py} shares no code with the first one. It takes exponential samples and decimal numbers with $60$
digits. It tests the theorems for $500$ random choices of all parameters with $n,n'\le12$, the lemmas of Section~\ref{sec:riccati} for
$210$ choices of $r$, $a$, $\kappa$, of which $61$ have $\kappa=a-1$, equation \eqref{eq:flow} and Proposition~\ref{prop:one} for $70$
choices, and Proposition~\ref{prop:convex} for $m,n\le6$. For the questions above it checks the numbers in (2), and it compares
$\prec_{\SI}$ and $\prec_{\RHR}$ for all $n,n'\le6$ on a grid of levels.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}